\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[width=162mm,height=246mm,centering,headheight=15pt,headsep=13pt,footskip=25pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage{tikz,fancyhdr}
\usepackage{hyperref}
\definecolor{ink}{HTML}{172F49}
\definecolor{sea}{HTML}{006A66}
\definecolor{copper}{HTML}{AD4826}
\definecolor{dimtext}{HTML}{51657A}
\hypersetup{colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
 pdftitle={Hidden Parameters and Third-Order Identifiability in Tensor Price Geometry},
 pdfauthor={Jiankun Su},pdfsubject={Inverse problems for asymptotic wire costs},
 pdfkeywords={CAT(0), effective resistance, cycle space, tensor spectrum, higher-order linearization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\bfseries\color{ink}#1.}\enspace}
\newcommand{\R}{\mathbb R}
\newcommand{\Czero}{\mathrm{CAT}(0)}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\area}{\mathcal U}
\newcommand{\cone}{\mathcal N}
\newcommand{\M}{\mathcal M}
\newcommand{\e}{\mathbf e}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexag}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\ddoi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Hidden Parameters and Third-Order\\[5pt]
Identifiability in Tensor Price Geometry\par}
\vspace{12pt}
{\large Jiankun Su\par}
\vspace{3pt}{\small Independent Researcher\par}
\end{center}
\begin{abstract}
An observer increases one wire demand at a time and measures the optimal
total cost. We construct a network from each connected simple graph
with $n$ vertices and $m$ edges. On a nonempty open set of positive
demands, the cost, its gradient and its full Hessian in the accessible
variables leave exactly $m-n+1$ parameters undetermined. The ambiguity
is an open convex set in the cycle space. Pure third derivatives recover
all demands, with no mixed measurements. The proof converts second
derivatives into effective resistances and third derivatives into a
linear system with the entrywise cube of a transfer matrix. On a
single cycle, any one pure third derivative suffices. An arbitrary
positive load on the dominant edge also suffices once the lower orders
are known, with an explicit error bound for imperfect lower data.
On compact subsets we obtain finite measurements and a
sharp cubic small-load scale for distinguishing backgrounds with the
same lower-order data.
\end{abstract}

\section{What can a local change in demand reveal?}
Consider the four cells of a two-by-two grid. Each cell carries two unknown
positive demands, one on each diagonal. A probe can add demand to the
diagonal joining two boundary midpoints. It cannot reach the central
vertex. How much can it infer about the eight demands from the resulting
changes in a single optimized cost?

In the tensor model each side can supply independent binary wires.
One pays for the largest number of supply wires used in any term of
an asymptotic decomposition. The cost is a maximum of weighted sums
of distances, so a change in one demand can move the entire optimal
configuration. We study the information in that movement.

Consider two backgrounds of total cost $8$. In both, the four observed
first derivatives of the cost are
\[
 2\big(\sin(3\pi/8),\sin(\pi/8),\sin(\pi/8),\sin(\pi/8)\big).
\]
The two Hessians agree on every pair of accessible probes. Yet at the first probe, every positive
load makes one background strictly more expensive than the other.
Section~\ref{sec:cycle} gives the two backgrounds explicitly. Their
price difference starts at order three.

The cancellation has a graph-theoretic explanation. At the optimum,
one component of the demands acts normally to the allowed angle
variations. Its first-order contribution vanishes on these variations.
Its second-order contribution also vanishes, because it multiplies a
sine at the origin. The cubic terms retain the missing component.
We show that this remains true when several cycles share edges.

Our main result, Theorem~\ref{thm:main}, counts the missing parameters
and the measurements needed to recover them. The count depends on the
graph indexing the probes. Even on a fixed graph it can change when
the demands move to another region. Theorem~\ref{thm:cycle} gives a
single-load test on a cycle, with a stability estimate in
Proposition~\ref{prop:finite}. Theorem~\ref{thm:finite} explains what
becomes difficult if prices are recorded only to a given accuracy.
The tensor interpretation in Section~\ref{sec:tensor} uses the same
cost convention as \cite{Su}.

\newpage
\section{Sites, demands and observations}\label{sec:sites}
Let $H=(V,E)$ be a finite connected simple graph with $n\ge2$ vertices,
$m$ edges and cycle rank $r=m-n+1$. Build a supply graph $S(H)$ with
a hub $O$, one terminal $P_v$ per vertex, and one site $Q_e$ per edge.
For $e=uv$, the four sides of $OP_uQ_eP_v$ are supply edges.
A shared spoke is a single edge. The two diagonals carry demands
$a_e$ on $P_uP_v$ and $b_e$ on $OQ_e$. The graph $H$ indexes the
accessible probes. In general its terminals need not lie on one outer face.

\begin{center}
\begin{tikzpicture}[scale=.96,every node/.style={font=\small}]
\begin{scope}
\draw[ink,thick] (-1.36,-1.36) grid[step=1.36] (1.36,1.36);
\draw[copper,densely dashed,thick] (0,0)--(1.36,1.36);
\node[copper] at (1.04,.62) {$b_1$};
\draw[sea,line width=1.35pt] (0,1.36)--(1.36,0)--(0,-1.36)--(-1.36,0)--cycle;
\draw[sea,line width=2.1pt] (0,1.36)--(1.36,0);
\draw[sea,thin,->,>=stealth] (1.73,.98) node[right] {$a_1+q$} -- (.59,.81);
\foreach \i in {-1.36,1.36}{\foreach \k in {-1.36,1.36}{\fill[ink] (\i,\k) circle (1.9pt);}}
\foreach \i/\x/\y/\d in {1/0/1.36/above,2/1.36/0/right,3/0/-1.36/below,4/-1.36/0/left}{
\fill[sea] (\x,\y) circle (2.35pt) node[\d] {$P_{\i}$};}
\fill[ink] (0,0) circle (2pt) node[below left] {$O$};
\node[above] at (1.36,1.36) {$Q_1$};
\node[font=\small\sffamily\color{ink}] at (0,-2.16) {(a) Supply and probes};
\end{scope}
\begin{scope}[shift={(5.70,0)}]
\coordinate (u) at (0,0); \coordinate (v) at (4,0);
\coordinate (x) at (1.25,1.14); \coordinate (y) at (2.75,1.14);
\coordinate (w) at (1.25,-1.14); \coordinate (z) at (2.75,-1.14);
\foreach \srcnode/\dstnode in {u/x,x/y,y/v,u/w,w/z,z/v}{
  \draw[sea,thick,->,>=stealth,shorten >=3pt] (\srcnode)--(\dstnode);}
\draw[copper,very thick,->,>=stealth,shorten >=3pt] (u)--(v) node[midway,above] {shared edge};
\foreach \srcnode/\loc in {u/left,v/right,x/above,y/above,w/below,z/below}{
  \fill[ink] (\srcnode) circle (2pt) node[\loc] {$\srcnode$};}
\node[font=\small\sffamily\color{ink}] at (2,-2.16) {(b) Two cycles in $H$};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent{\small\textbf{Figure 1.} Left, $S(C_4)$ in black with the four accessible
diagonals in green. Only one hidden diagonal is drawn. Right, the index
graph alone. The direct edge and each three-edge path have the same
total angle at a regular optimum.}

\topic{Metric assumptions}
Fix a compact family $\M$ of pseudometrics on the sites, with supply
edges of length at most one. Assume that each table, after identification
of coincident sites, embeds in a geodesic $\Czero$ space. Assume also that
$\M$ contains all planar Euclidean placements with maximum supply edge
one, allowing coincidences. The same family is used in every measurement.
Section~\ref{sec:tensor} checks these hypotheses for spectral wire prices.

\topic{Price convention}
For a table $d$, put $x_e=d(P_u,P_v)$ and $y_e=d(O,Q_e)$. Define the
total price $C$ and the half-price $G$ by
\begin{equation}\label{cost}
 C(a,b)=2G(a,b)=\max_{d\in\M}\sum_{e\in E}(a_e x_e+b_e y_e).
\end{equation}
Only $a$ can be perturbed. For the coordinate vector $\e_i$, write
$G_i(q)=G(a+q\e_i,b)$, $q\ge0$. Each experiment starts from the same
background and optimizes afresh. All probe derivatives without an explicit load are at zero
and are obtainable as right derivatives. We call the lists
$(G_i^{(k)}(0))_{i\in E}$ the pure data of order $k$.

\topic{Scope of the inverse problem}
The supply graph, the probe labels and the price scale are known.
The quantities to reconstruct are the $2m$ scalar demands. Neither
the optimizing metric nor the individual terms of the sum in
\eqref{cost} are observed. With an unknown scale even a change of
units could be mistaken for a different background. The unit bound
on supply lengths and the specified increments fix both units.

\newpage
\section{The identifiable parameters}\label{sec:main}
Orient $H$ and let $B$ be its vertex-by-edge incidence matrix, with
$+1$ at the head. Put $W=\im B\T$ and $Z=\ker B=W^\perp$. For an edge
$i$ and an alternative simple directed path $p$ with the same start and
end, set
\[
 d_{i,p}=\e_i-\sum_{j\in p}\e_j,\qquad
 \cone=\operatorname{cone}\{d_{i,p}\}\subset Z .
\]
The cone generated by no vectors is $\{0\}$. Use orientations for which
$\operatorname{span}\cone=Z$ and the set of $t$ in \eqref{coords} is
nonempty. For vectors $t,h,z$ take
\begin{equation}\label{coords}
 t\in W\cap(0,\pi/2)^m,\qquad h\in(0,\infty)^m,\qquad
 z\in\relint\cone .
\end{equation}
Here relative interior is taken in $Z$. With $c_i=\cos t_i$ and
$f_i=\sin t_i$, define
\begin{equation}\label{param}
 a_i=h_i f_i+z_i c_i,\qquad b_i=h_i c_i-z_i f_i .
\end{equation}
Keep only positive $a,b$. Let $\area$ be the union of these backgrounds
over the indicated orientations. We call them regular in this paper.

\begin{theorem}[Identification by order]\label{thm:main}
For every $H$ as above, $\area$ is nonempty and open in $\R^{2m}$.
On $\area$ the price is smooth. The pure first and second data determine
$t,h$ and the spaces $W,Z$, without being given an orientation of the edges.
All regular backgrounds with those data are given exactly by
\eqref{param} with
\begin{equation}\label{fiber}
 z\in\relint\cone,\qquad -h_i\tan t_i<z_i<h_i\cot t_i \quad(i\in E).
\end{equation}
This relatively open convex set has dimension $r$. The baseline and
the entire Hessian in $a$ are constant on it. The pure third data recover
$z$. After the lower orders are known, $r$ suitably chosen pure third
derivatives suffice, and fewer scalar third derivatives cannot separate
the fiber if $r>0$.
\end{theorem}

\topic{Why the region exists}
Run depth-first search from a root. In an undirected graph every edge
has endpoints related by ancestry. Indeed, a search cannot finish a
subtree with an unvisited neighbor. Orient all edges toward descendants.
For each non-tree edge the downward tree path is an alternative.
Their vectors $d_{i,p}$ form a basis of $Z$, by their distinct non-tree
coordinates. Use vertex depths times a sufficiently small positive number
as potentials for $t=B\T\phi$. Choose $h>0$ and a sufficiently small
$z$ in the relative interior. For a tree use $z=0$.

The dimension in Theorem~\ref{thm:main} concerns the specified regular
region of this construction. It need not hold for every choice of
demands, even on one cycle. For example, $S(C_4)$ has four cells
but the graph $C_4$ of available probes has only one independent cycle.
It is this latter number that gives the ambiguity in the opening example.

\topic{What to measure}
In Theorem~\ref{thm:main} the $r$ rows for the third derivatives can
depend on the first two orders. Measuring all $m$ pure third derivatives
instead gives a fixed prescription. On a single cycle every row works,
as proved in Section~\ref{sec:cycle}. Section~\ref{sec:noise} replaces
derivatives by finitely many price observations.

\newpage
\section{Reducing the price to angles}\label{sec:angles}
For $w\in[0,\pi/2]^m$ write
\[
 F(w)=\sum_i(a_i\sin w_i+b_i\cos w_i).
\]
For every simple path $p$ joining the endpoints of an edge $i$ without
using it, impose the unoriented path inequality
\begin{equation}\label{path}
 w_i\le\sum_{j\in p}w_j .
\end{equation}
Let $D$ be the part of the box satisfying all these inequalities.

\begin{lemma}\label{lem:price}
For positive demands, $G\le\max_{w\in D} F(w)$. For a regular
representation, equality holds with unique maximizing angle vector $t$
and $G=\sum_i h_i$.
\end{lemma}
\begin{proof}
Put $\ell_v=d(O,P_v)$. On $OP_uQ_iP_v$ the quadrilateral inequality
gives $x_i^2+y_i^2\le \ell_u^2+\ell_v^2+2$. Indeed the squared
midpoint inequality applied to the midpoint of $P_uP_v$ from $O$ and
$Q_i$, followed by the triangle inequality, gives the sum of the four
squared side lengths as an upper bound.

Lift only $O$ and the terminals into the product of the ambient space
with $\R^n$, with the squared product distance equal to the sum of
the squared distances. The extra coordinates are $0$ at $O$ and
$\sqrt{1-\ell_v^2}\,\e_v$ at $P_v$. The product is $\Czero$ by the
squared midpoint inequality. Its spokes have length one. The lifted
terminal distance $X_i$ satisfies
\[
 X_i^2=x_i^2+2-\ell_u^2-\ell_v^2,\qquad X_i^2+y_i^2\le4 .
\]
Here $y_i$ is still measured in the original table. Thus the score
divided by two is at most $F(w)$ for $w_i=\arcsin(X_i/2)$.

The comparison angle at the hub between unit spokes is $2w_i$.
These comparison angles obey the triangle inequality. To see this,
take three spokes with consecutive comparison angles $A,B$.
If $A+B\ge\pi$ there is nothing to show. Otherwise draw the two
comparison triangles on opposite sides of their common radius. The
chord between the outer tips meets that radius. Use the point at the
same radius in the ambient space. Triangle comparison bounds the
two pieces of the route through it by the two pieces of the chord.
Thus the outer distance is at most $2\sin((A+B)/2)$. Zero angles are
immediate. Iteration gives \eqref{path}.

For regular data $t=B\T\phi$ lies in $D$ by the triangle inequality
on the line. The gradient $\nabla F(t)=z$ is a nonnegative combination
of tight normals in \eqref{path}. Strict concavity gives a unique maximum.
For equality, set $O=0$, $P_v=(\cos 2\phi_v,\sin 2\phi_v)$ and
$Q_i=P_u+P_v$. All supply edges have length one and the diagonals
have lengths $2f_i,2c_i$. This attains $F(t)=\sum_i h_i$.
\end{proof}

\topic{A limitation}
If $H$ is a tree, $Z=0$ and order two suffices. Even when $H$ is a
cycle, some open sets of positive demands permit independent face
maxima. For example, take $H=C_4$ and four unit vectors in $\R^4$
whose Gram matrix has diagonal one, prescribed small adjacent entries
and zero opposite entries. It is positive definite by diagonal dominance.
With $P_v$ these vectors and $Q_i=P_u+P_v$, each half-angle can
vary independently near $\pi/4$. In the spectral model the price
there is $2\sum_i\sqrt{a_i^2+b_i^2}$ by choosing the adjacent entries
$\cos(2\arctan(a_i/b_i))$. First and second data then recover all
demands separately. The cycle count in the theorem requires regularity.

\newpage
\section{What the first two orders determine}\label{sec:low}
\topic{Local coordinates}
For a fixed admissible orientation, the map \eqref{param} is locally
invertible. Indeed, if $\delta a=\delta b=0$, differentiating
$z_i=a_i\cos t_i-b_i\sin t_i$ gives
$\delta z=-D_h\delta t$ with $D_h=\diag(h)$. Since $\delta t\in W$
and $\delta z\in Z$, positivity gives $\delta t=0$, then
$\delta z=\delta h=0$. The dimensions add up to $2m$. The inverse
function theorem now proves openness and local smoothness. Lemma~\ref{lem:price}
makes $t$ unique even where charts overlap. Equations \eqref{param}
then make $h,z$ unique as well.

\topic{First derivatives}
For a perturbation of $a$, the term $z\T\delta t$ vanishes. Hence
\begin{equation}\label{first}
 G_i'(0)=f_i .
\end{equation}
In particular $t$ is known. Form the normals of all tight inequalities
\eqref{path} at this $t$. In every representation as oriented potential
differences, equality along a path forces every step to have the same
sign as the overall change. All steps have positive absolute length.
Thus these tight normals are exactly the generators of $\cone$,
independent of the representing orientation. Their span is $Z$, and
orthogonal complementation recovers $W$.

\topic{Second derivatives}
For $g\in\R^m$ let $Pg$ be the unique vector in $W$ with
$D_hPg-g\in Z$. If $N$ has orthonormal columns spanning $W$, then
\begin{equation}\label{P}
 P=N(N\T D_h N)^{-1}N\T=B\T(BD_h B\T)^+ B ,
\end{equation}
where $+$ denotes the Moore--Penrose inverse. Both formulas satisfy
the defining equations. Differentiating $z$ along probe $i$ gives
$v=t'(0)=c_i P\e_i$. Therefore
\begin{equation}\label{second}
 \nabla_a^2G=D_c P D_c,\qquad p_i:=G_i''(0)/c_i^2=P_{ii}.
\end{equation}
Here and below $D_c=\diag(c)$. In the auxiliary electrical network on
$H$ with conductances $h_i$, $p_i$ is the effective resistance between
the endpoints of $i$. Recovery of conductances from these quantities
also follows from graphical matrix completion \cite[Props.~3.3 and
4.6]{HES}. We give a quantitative argument that works for the next
derivative too.

\begin{lemma}[Entrywise powers]\label{lem:powers}
Write $P^{\circ k}=(P_{ij}^k)_{ij}$.
For $k=2,3$, if $h_i\le H_*$ and the maximum degree is $\Delta$, then
\begin{equation}\label{bound}
 P^{\circ k}\succeq \frac{2^k-2}{(2\Delta H_*)^k}\,I_m .
\end{equation}
\end{lemma}

\begin{proof}
Write $L=BD_h B\T$, $b^{[i]}=B\e_i$, and $A=(L^+)^{1/2}$.
On $\mathbf 1^\perp$, the smallest eigenvalue of $A$ is at least
$(2\Delta H_*)^{-1/2}$, since
$\sum_{uv}h_{uv}(x_u-x_v)^2\le 2\Delta H_*\|x\|_2^2$.
The Gram formula in \eqref{P} gives
\[
 x\T P^{\circ k}x=
 \left\| A^{\otimes k}\sum_i x_i(b^{[i]})^{\otimes k}\right\|_2^2 .
\]
The sum lies in $(\mathbf 1^\perp)^{\otimes k}$. Before applying
$A^{\otimes k}$, each edge $uv$ contributes $2^k-2$ coordinates
indexed by tuples containing both $u$ and $v$ and no other vertex.
Each has magnitude $|x_{uv}|$. No other edge contributes there since
the graph is simple. Summing only these squares proves \eqref{bound}.
\end{proof}

\newpage
Differentiation of the first formula in \eqref{P} gives
$\delta P=-P\diag(\delta h)P$, hence $\delta p=-P^{\circ 2}\delta h$.
Integrating along a segment of positive $h$'s bounded by $H_*$ and taking
the inner product with their difference shows
\begin{equation}\label{inv2}
 \|h-\tilde h\|_2\le \tfrac12(2\Delta H_*)^2\|p-\tilde p\|_2 .
\end{equation}
Consequently $h$ is unique and has a smooth local inverse from $p$.
For exact data it is the unique maximizer over positive $h$ of
$\log\det(N\T D_h N)-p\T h$, since its gradient vanishes there and
the Hessian is negative definite. Existence here uses consistency.

\section{The missing cycle coordinates}\label{sec:third}
The lower data now give precisely \eqref{fiber}. Necessity follows by
solving the positivity conditions in \eqref{param}. Conversely, every
such $z$ preserves $G$, \eqref{first} and \eqref{second}. This also
explains why adding mixed second derivatives cannot help.

\begin{prop}[Cubic response]\label{prop:cubic}
For each $i$ put
\begin{equation}\label{third}
 R_i=-\frac{G_i'''(0)+3f_i c_i^2 p_i^2}{c_i^3}.
 \qquad\text{Then}\qquad R=P^{\circ 3}z .
\end{equation}
In particular, at fixed $t,h$,
$\|z-\tilde z\|_2\le(2\Delta H_*)^3\|R-\tilde R\|_2/6$.
\end{prop}
\begin{proof}
Write $\delta=t(q)-t=qv+q^2w/2+O(q^3)$ in $W$, where
$v=c_i P\e_i$. The exact expression for the half-price is
\[
 G_i(q)=\sum_j(h_j\cos\delta_j+z_j\sin\delta_j)
             +q\sin(t_i+\delta_i).
\]
The term $z\T\delta$ vanishes. The cubic coefficient involving $w$
is $(c_iw_i-v\T D_hw)/2=0$. The remaining cubic terms give
\[
 G_i'''(0)=-3f_i v_i^2-\sum_j z_j v_j^3 .
\]
Substitute $v$ and apply Lemma~\ref{lem:powers}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
For any basis matrix $U$ of $Z$, $P^{\circ 3}U$ has rank $r$.
Select $r$ independent rows after recovering $P$. Conversely the third
derivative in any accessible direction $g$ is affine in $z$ on the
fiber. Indeed the same expansion uses $v=PD_cg$ and replaces
$f_i v_i^2$ by $\sum_i g_i f_i v_i^2$. Polarization gives the assertion
for mixed third derivatives as well. Fewer than $r$ scalar readings
leave a nonzero null direction through each interior point. This remains
true if directions are chosen from earlier readings, since motion along
that null direction preserves all the readings and hence all choices.
\end{proof}

\topic{Two interacting cycles}
In Figure~1(b) set $h_i=1$ and increase the potential by
$\theta\in(0,\pi/6)$ at each step along either three-edge path.
The two path multipliers $\lambda,\mu>0$ give $z_{uv}=\lambda+\mu$
and values $-\lambda,-\mu$ on the respective paths. Positivity of
$a$ on the paths and of $b$ on the shared edge gives the entire fiber
\[
 0<\lambda,\mu<\tan\theta,\qquad \lambda+\mu<\cot(3\theta).
\]
At $\theta=\pi/12$ the fiber is an open square since
$2\tan(\pi/12)=4-2\sqrt3<1$. At $\theta=\pi/8$ it is an open
triangle since both bounds equal $\sqrt2-1$. When
$\tan\theta<\cot(3\theta)<2\tan\theta$, cutting off one corner
of the square gives an open pentagon.

In all three cases $p_{uv}=3/5$ and $p_i=11/15$ on the paths
(the alternative resistance for a path edge is $2+3/4$).
In the spectral family, swapping the paths permutes sites and hence
preserves every shared-edge price at any load. Two suitably chosen
pure third derivatives distinguish all points of the fiber.

\newpage
\section{One cycle and one finite load}\label{sec:cycle}
For a simple cycle of length $m\ge3$, put
$R_i^0=\sqrt{a_i^2+b_i^2}$ and $\alpha_i=\arctan(a_i/b_i)$.
Suppose, after relabeling, that
\begin{equation}\label{dom}
 \alpha_1>\alpha_2+\cdots+\alpha_m .
\end{equation}
Write $s=(1,-1,\dots,-1)$. Orient the long path in the same
direction as edge 1. Then $Z=\R s$ and $\cone=\R_+ s$.
There is a unique solution
\begin{equation}\label{root}
 t_i=\alpha_i-s_i\arcsin(\lambda/R_i^0),\qquad s\T t=0,\qquad
 0<\lambda<\min(a_1,b_2,\ldots,b_m).
\end{equation}
Indeed $s\T t$ decreases strictly from a positive value to a negative
one, as $t_1$ reaches zero or another angle reaches $\pi/2$.
Thus \eqref{param} holds with $z=\lambda s$ and
$h_i=\sqrt{(R_i^0)^2-\lambda^2}$. This also proves
$C=2\sum_i\sqrt{(R_i^0)^2-\lambda^2}$. Conversely the regular
coordinates with this orientation imply \eqref{dom} by \eqref{root}.
The dominant edge is detected by the largest first derivative.

In these coordinates the entire ambiguity after two orders is the
open interval
\[
 0<\lambda<\min\{h_1\cot t_1,\ \min_{j>1}h_j\tan t_j\}.
\]
In particular, when $m=4$ this interval parametrizes all eight
demands in the strict dominance region consistent with the data.

\begin{theorem}\label{thm:cycle}
Under \eqref{dom}, once the pure first and second data are known,
any single pure third derivative identifies the background. Alternatively,
$G_1(q)$ for any single $q>0$ identifies it. For loads on edge 1 the absolute price gap between any two distinct
backgrounds in the same fiber grows strictly with $q$.
\end{theorem}
\begin{proof}
Set $u_i=1/h_i$, $U_0=\sum_j u_j$. Projecting off $s$ gives
$P_{ij}=u_i\mathbf{1}_{i=j}-s_i s_j u_i u_j/U_0$. Hence
\[
 (P^{\circ3}s)_i=s_i(u_i/U_0)^3
 \left[\left(\sum_{j\ne i}u_j\right)^3-\sum_{j\ne i}u_j^3\right]\ne0 .
\]
Use \eqref{third}. For the finite alternative keep $t,h$ fixed and
vary $\lambda$ in \eqref{fiber}. Loading edge 1 increases $\alpha_1$,
so the loaded angle $T$ stays on the same branch for all finite $q>0$.
Let $\delta=T-t$. Since $\partial_q T_j=\cos T_1\,P_{j1}(q)>0$
for $j>1$, these $\delta_j$ increase from zero, with
$\delta_1=\sum_{j>1}\delta_j<\pi/2$. Stationarity on $W$ gives
\[
 \partial_\lambda G_1(q)=\sin\delta_1-\sum_{j>1}\sin\delta_j .
\]
It vanishes at $q=0$. Its $q$-derivative is
$\sum_{j>1}(\cos\delta_1-\cos\delta_j)\partial_q T_j<0$.
Integration between two multipliers proves both finite-load claims.
\end{proof}

\topic{An explicit pair}
On $C_4$ take $h_i=1$ and $t=(3,1,1,1)\pi/8$ in \eqref{param}.
Choose $\lambda=1/10$ or $3/10$, both less than $\tan(\pi/8)$.
These are the two backgrounds on page one. Denote their total prices
after a probe on edge 1 by $C_{1/10}(q)$ and $C_{3/10}(q)$. Then
\begin{equation}\label{sample}
 C_{1/10}(q)-C_{3/10}(q)=
 \frac{\cos^3(3\pi/8)}{40}\,q^3+O(q^4).
\end{equation}
Indeed $(P^{\circ3}s)_1=3/8$ and the total price is twice the
half-price. Theorem~\ref{thm:cycle} proves strict separation beyond
the reach of this expansion.

\newpage
\section{A finite probe with imperfect lower data}\label{sec:strong}
Suppose that two candidate backgrounds on the same cycle agree on
which edge is dominant but may disagree on all measured values. The
next estimate uses just one additional price and gives an explicit
constant for any load. It does not require a common fiber.

\begin{prop}\label{prop:finite}
Use tildes for the second background and $\Delta$ for differences.
Assume \eqref{dom} in both cases. Fix bounds $d,M>0$ such that, for
both backgrounds and every $i$,
\[
 \min(a_i,b_i)\ge d,\qquad R_i^0\le M.
\]
For $q>0$ set
\[
 \eta(q)=\frac{d^2}{2m}\left(\frac1{M^2}-\frac1{(M+q)^2}\right),
 \qquad \kappa(q)=2\sin\eta(q)\,(1-\cos\eta(q)).
\]
Then
\begin{equation}\label{noisyone}
 \kappa(q)|\Delta\lambda|
 \le |\Delta G_1(q)|+\|\Delta h\|_1+M\|\Delta t\|_1 .
\end{equation}
\end{prop}
\begin{proof}
First work at either background. At load $x\ge0$ the new coefficients
satisfy $d\le h_i(x)\le M+x$, by taking the scalar product of the
loaded demand pair with $(\sin T_i,\cos T_i)$. Also
$\cos T_1\ge\cos\alpha_1(x)\ge d/(M+x)$ by \eqref{root}.
The formula for $P$ in Theorem~\ref{thm:cycle} gives, for $j>1$,
\[
 \frac{dT_j}{dx}
 =\frac{\cos T_1}{h_1(x)h_j(x)\sum_i 1/h_i(x)}
 \ge\frac{d^2}{m(M+x)^3}.
\]
Thus each $\delta_j$ for $j>1$ is at least $\eta(q)$. The function
$\sum_{j>1}\sin\delta_j-\sin(\sum_{j>1}\delta_j)$ is increasing in
each argument while their sum is below $\pi/2$. Retaining only two
increments of size $\eta(q)$ gives the lower bound $\kappa(q)$.

Assume $\tilde\lambda\ge\lambda$. Evaluate the first loaded objective
at the second optimizer $\tilde T$, a feasible planar placement.
Holding $\tilde t,\tilde h$ fixed and decreasing the multiplier to
$\lambda$ raises the score there by at least
$\kappa(q)(\tilde\lambda-\lambda)$ by the preceding paragraph.
Now change $(\tilde h,\tilde t)$ to $(h,t)$, first changing $h$ and
then rotating each pair through its angle difference. The loss is at
most $\|\Delta h\|_1+M\|\Delta t\|_1$, since the rotated pairs have
length $\sqrt{h_i^2+\lambda^2}\le M$. The extra load cancels in the
comparison. Maximizing the first objective gives \eqref{noisyone}.
This argument only evaluates linear scores at intermediate weights.
It does not require those weights to be positive.
\end{proof}

\topic{From measured derivatives}
Put $g_i=G_i''(0)$. Since $t_i\le t_1<\alpha_1$ and $P_{ii}\le 1/h_i$
by the cycle formula, we have
\[
 \|\Delta t\|_2\le (M/d)\|\Delta f\|_2,\quad
 \|\Delta p\|_2\le (M/d)^2
       \big(\|\Delta g\|_2+2\|\Delta f\|_2/d\big).
\]
Indeed $g_i=(1-f_i^2)p_i$. Use \eqref{inv2} with maximum degree two
to bound $\|\Delta h\|_2\le8M^2\|\Delta p\|_2$. The factor
$\kappa(q)$ grows from order $q^3$ to a positive limit. For fixed
$d,M$ these estimates compare feasible candidates using errors in
the first two derivatives and one half-price.

\topic{Numerical evaluation}
At small loads, subtraction can erase the signal in $1-\cos\eta$.
Both subtractions can be avoided by writing
\[
 \eta(q)=\frac{d^2q(2M+q)}{2mM^2(M+q)^2},\qquad
 \kappa(q)=4\sin\eta(q)\,\sin^2\!\big(\eta(q)/2\big).
\]

\newpage
\section{Finite measurements and absolute errors}\label{sec:noise}
\begin{theorem}[Small loads]\label{thm:finite}
Let $K\subset\area$ be compact. For a background $x=(a,b)$ let
$Y_\tau(x)$ collect the baseline total price and the total prices
at loads $\tau,2\tau,3\tau$ on each edge separately. There exist
$A_K,\tau_K>0$ such that for $x,x'\in K$ and $0<\tau<\tau_K$,
\begin{equation}\label{lownoise}
 \|Y_\tau(x)-Y_\tau(x')\|_\infty\ge A_K\tau^3\|x-x'\|_2 .
\end{equation}
On a single cycle only one preselected edge needs the third load.
If $K$ contains two distinct backgrounds on the same fiber, the
power three cannot be decreased, even using all nonnegative simultaneous
loads of norm at most $3\tau$.
\end{theorem}
\begin{proof}
Let $J$ collect the pure derivatives through order three, retaining
only the chosen third derivative in the cycle case. It is injective
and has full column rank. In a local chart the inverse first takes
arcsines, then inverts $h\mapsto p$ by Lemma~\ref{lem:powers}, and
finally uses \eqref{third} or Theorem~\ref{thm:cycle}. These steps give
a smooth local left inverse.

Replace each derivative by its forward difference divided by the
appropriate power of $\tau$, first dividing the measured prices by
two. The resulting $J_\tau$ converges to $J$ in $C^1$ on a compact
neighborhood of $K$ inside $\area$. In fact the normalized $k$th
difference is the average of the $k$th derivative at loads
$\tau(u_1+\dots+u_k)$ for $u\in[0,1]^k$. Smoothness also permits a
derivative in the background. All these small loads stay in $\area$.

For clarity, the compactness argument is local in the open set, which
may be disconnected. On a small ball about each point of $K$ the
derivative of $J_\tau$ differs from the center derivative of $J$ by
less than half its smallest singular value for sufficiently small $\tau$.
Integration on chords and a finite cover give a uniform lower
Lipschitz bound for close pairs. For pairs at least that far apart,
compactness, injectivity and uniform convergence give a positive
separation, hence another lower Lipschitz bound. This is the same
perturbation principle used for discrete boundary data in
\cite[Lemma~6.1]{BDGJ}. For $\tau\le1$ the difference operator from
$Y_\tau$ to $J_\tau$ has $\ell_\infty$ norm at most $4/\tau^3$.
Norm equivalence gives \eqref{lownoise}.

Finally fix two distinct points of $K$ on one fiber. Their baseline,
gradient and full Hessian agree. Taylor's formula bounds the difference
of the two prices by $O(\tau^3)$ uniformly on the stated ball of loads.
No lower bound with a smaller power is possible.
\end{proof}

\topic{Number of experiments}
The full design uses $1+3m$ prices. On $C_4$ ten suffice. Measure
one baseline, two loads per accessible diagonal and one further
load on any one diagonal. The selected diagonal need not be dominant
for this small-load design. The arbitrary-load alternative
in Theorem~\ref{thm:cycle} uses the dominant diagonal and presupposes
the lower derivatives. Neither count is a lower bound on the number
of general finite-price queries.

\topic{Noise convention}
If the absolute error in each total price is at most $\epsilon$, a
least-residual fit in the supremum norm over $K$ has parameter error
at most $2\epsilon/(A_K\tau^3)$. For the pair used in the last part
of the proof, errors of order $\tau^3$ can make both yield the same
record by taking midpoint observations. The theorem does not specify
a best step size. A larger load can cross a change of active constraints.

\newpage
\section{Why the model includes tensor prices}\label{sec:tensor}
We recall the wire model of \cite{Su} to specify the resource whose
price is measured. Work over the reals with
one factor per site of $S(H)$. A wire $E_{uv}$ is the binary diagonal
tensor at two sites and a unit factor elsewhere. A spectral point $F$
is normalized, nonnegative, additive for direct sums, multiplicative
for tensor products, and monotone under local linear restrictions.
Put
\[
 d_F(u,v)=\log_2 F(E_{uv}),\qquad
 L_F=\max_{e\ {\rm supply}}d_F(e),\qquad \rho_F=d_F/L_F .
\]
Contraction of successive wires gives the triangle inequality. Set
the diagonal to zero. Equating labels along a spanning tree produces
the all-site binary diagonal, whose value is two. Thus $L_F$ is at
least the reciprocal of the number of tree edges. Every coordinate
of a spectral point is bounded by tensor rank, so compactness follows
from the closed defining conditions in the product of these intervals.

The family of $\rho_F$ satisfies Section~\ref{sec:sites}. The geodesic
extension and curvature assertions of \cite[Cor.~3.4 and Thm.~4.3]{OpenAI}
give the first condition. The Euclidean price theorem
\cite[Thm.~1.1]{OpenAI} realizes Euclidean distances up to a common
factor, removed by normalization. Coincident sites follow by continuity
and compactness. The following interpretation is recalled from \cite{Su}.

\begin{prop}[Asymptotic budget]\label{prop:tensor}
For integral demands, let $T$ be the product of the requested independent
wires. Write $T^{\otimes N}$ as an ordinary sum of $2^{o(N)}$ tensors,
each obtainable by local linear maps from a product of supply wires.
Charge the greatest number of wires in any one summand, allowing a different
allocation in each. The infimum of the limsup charge per copy is
\eqref{cost} for the family $\{\rho_F\}$.
\end{prop}
\begin{proof}
Let $R=\max_F\log_2 F(T)/L_F$, equal to \eqref{cost} by multiplicativity.
An ordinary sum is a restriction of the corresponding direct sum, so a
charge $k_N$ gives $N\log_2 F(T)\le k_N L_F+o(N)$ for each $F$.

For the reverse bound let $p\ge1$, $b=\lfloor pR\rfloor+1$, and
$Y=\bigoplus_{e\ {\rm supply}}E_e^{\otimes b}$. Every $F$ satisfies
$F(T^{\otimes p})<F(Y)$. By strict comparison
\cite[Lemma~2.2]{OpenAI}, for some integer $K_p$ and every $l\ge1$,
$T^{\otimes pl}$ is a restriction of $K_p$ direct copies of
$Y^{\otimes l}$. With $l=\lceil N/p\rceil$, discard the surplus
copies by contracting them to scalars. Restrict the maps to each
direct summand separately. With $s$ supply edges this gives at most
$K_p s^l$ terms, each of charge $bl$. Use $p$ on successive blocks
$N_p\le N<N_{p+1}$ with strictly increasing
$N_p\ge p^2+p\lceil\log_2 K_p\rceil$. Now
$\log_2(K_p s^l)/N\to0$ and $bl/N\to R$.
\end{proof}

Real demands use the continuous homogeneous extension obtained by clearing
denominators and taking limits. Thus the probes are finite changes in an
asymptotic cost. The model permits cancellation and gives no finite-copy
implementation guarantee.

The distinction between the two graphs matters here. The wires used
to build the tensor run on the sides in $S(H)$. The Laplacian in
\eqref{P} lives on $H$, whose edges label the accessible demands.
Its conductances describe the second variation of the optimum.
No electrical dynamics on the supply graph is assumed.

\topic{The four-cell example in the companion paper}
The boundary measurements in \cite{Su} recover rectangle sums and
the magnitude of an angle defect. For the four cells in Figure~1(a),
the final example there gives $C<32$ when $(a_1,b_1)=(\sqrt{15},1)$
and the other three pairs are $(1,\sqrt{15})$.
Here $R_i^0=4$, $\alpha_1=\pi/2-\arcsin(1/4)$ and
$\alpha_j=\arcsin(1/4)$ for $j>1$. Solving \eqref{root} gives
\[
 \arcsin(\lambda/4)=\pi/8-\arcsin(1/4),\qquad
 C=32\cos\big(\pi/8-\arcsin(1/4)\big).
\]
Theorem~\ref{thm:cycle} also identifies which additional price
measurement separates backgrounds that agree to second order.

\newpage
\section{Relation to earlier work}
Notik \cite[Thms.~5--6]{Notik} treats incompatible minima of overlapping
cells and curvature on smooth surfaces. Grenfell \cite[Thm.~1.3]{Grenfell}
varies a shared-label price at fixed tree wire distances. Here the metric
family stays fixed and we vary the demand vector. The Euclidean angle
constraints have antecedents in cycle completion \cite{BJT}. The proof
of Lemma~\ref{lem:price} needs only one side of those constraints in a
general comparison space.

Cycle flows also parametrize equilibria of coupled oscillators
\cite{Manik}. The single-cycle equation \eqref{root} resembles the
current balance in a Josephson loop \cite[Eq.~(15)]{Miano}. Our input
changes one demand, and our scalar observation is an optimized price.
The effective-resistance step is related to Laplacian estimation
\cite[Prop.~1]{PO}. Higher-order linearization in inverse problems is
well established. In \cite[Prop.~2.2]{LLLS}, for example, the power in
a semilinear equation fixes the first order that contains an unknown
coefficient. Here the exponent three follows from the cancellation on
the cycle space and the nonsingularity of the entrywise cube.

\topic{Open questions}
When only part of the cycle space is generated by tight paths, the
planar construction need not attain the relaxed optimum. A useful
next case would have two overlapping cycles with only one tight path.
For finite measurements, an explicit bound on the admissible load
in terms of the distance to the boundary of $\area$ would complement
Theorem~\ref{thm:finite}.

\topic{Use of generative AI}
The author directed the investigation. OpenAI ChatGPT and Codex
contributed to the mathematical derivations, proof checks, literature
search, numerical tests and drafting of the text. The author is
responsible for the manuscript.

\end{document}